\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,needspace}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\stage}{v1.0.0}
\title{Sharp Fourth-Moment Widths of Equal-Weight\ Nonnegative Moment Fibers}
\author{Atsuo Sadahiro\\\small Independent Researcher\\ORCID: \href{https://orcid.org/0009-0007-0245-0426}{0009-0007-0245-0426}}
\date{14 December 2026 \quad | \quad \stage}
\hypersetup{pdftitle={Sharp Fourth-Moment Widths of Equal-Weight Nonnegative Moment Fibers},pdfauthor={Atsuo Sadahiro},pdfsubject={v1.0.0; computer-assisted mathematical manuscript}}
\begin{document}
\maketitle
\begin{abstract}
For probability vectors of length $m$, consider the fibers of the second and third power sums. We determine the largest difference $M_m$ of fourth elementary symmetric coefficients between vectors in the same fiber. The largest raw fourth-power-sum difference is $4M_m$. For $m\ge4$, the maximizing pair is unique up to permutations and exchange and has the form $(0,\ldots,0,a,a,b)$ and $(c,\ldots,c,d,d)$, with parameters given by a scalar moment-matching equation. The normalized width increases from $M_4=1/1024$ to an explicitly specified algebraic limit, approximately $0.00163824067397266$. We also obtain its first-order asymptotic convergence rate. The proof is computer-assisted: an analytic reduction, a signed counting-function characterization of fiber endpoints, and a finite collection of exact rational Bernstein certificates. Two executable checkers are supplied. The known boundary parametrizations of joint R\'enyi ranges and Vandermonde cells are distinguished from the global width optimization studied here.
\end{abstract}
\par\smallskip
\noindent\textbf{Verification status.} The author reports understanding the main theorem only. Full independent human verification of the proof has not been completed. This work is computer-assisted, not formally kernel-verified or externally refereed. Priority remains open. No physical interpretation is claimed.

\section{Statement and normalization}\label{sec:statement}
For a nonnegative vector $X=(X_1,\ldots,X_m)$, put
\[
 p_j(X)=\sum_{i=1}^m X_i^j,\qquad e_j(X)=\sum_{1\le i_1<\cdots<i_j\le m} X_{i_1}\cdots X_{i_j}.
\]
We use the notation $x^{[k]}$ for a block of $k$ identical entries, not a power. Define
\begin{equation}\label{eq:definition}
\begin{split}
 M_m=\max\{\abs{e_4(A)-e_4(B)}:\;& A,B\in\R_{\ge0}^{m},\quad p_1(A)=p_1(B)=1,\\
 &p_2(A)=p_2(B),\quad p_3(A)=p_3(B)\}.
\end{split}
\end{equation}
The feasible set is compact. Newton's identities imply that $M_m$ is one fourth the maximum absolute raw fourth-power-sum difference. In particular, if the common sum is $S\ge0$, the corresponding width is $M_mS^4$ by homogeneity (the case $S=0$ is trivial). For $m<4$ the width is zero, with the convention $e_4=0$. All equality classifications are modulo permutations within the lists and exchange of the lists.

\Needspace{12\baselineskip}
\begin{theorem}[Sharp width; computer-assisted]\label{thm:main}
For every integer $m\ge4$, the unique maximizing pair in \eqref{eq:definition} is
\begin{equation}\label{eq:family}
 A_m=(0^{[m-3]},a,a,b),\qquad B_m=(c^{[m-2]},d,d).
\end{equation}
For $m=4$,
\[
 (a,b,c,d)=\left(\frac14,\frac12,\frac{1-1/\sqrt{2}}4,\frac{1+1/\sqrt{2}}4\right),\qquad M_4=\frac1{1024}.
\]
For $m\ge5$, let $q$ be the unique root in $(1/3,1/2)$ of
\begin{equation}\label{eq:scalar}
 H_m(q)=2a(q)^3+b(q)^3-(m-2)c(q)^3-2d(q)^3=0,
\end{equation}
where
\begin{align*}
 a(q)&=\frac{1-\sqrt{(3q-1)/2}}3, & b(q)&=1-2a(q),\\
 c(q)&=\frac{1-\sqrt{2(mq-1)/(m-2)}}m, & d(q)&=\frac{1-(m-2)c(q)}2.
\end{align*}
The width is
\begin{equation}\label{eq:width}
 M_m=\frac{2a^4+b^4-(m-2)c^4-2d^4}{4}=e_4(B_m).
\end{equation}
The sequence $(M_m)_{m\ge4}$ is strictly increasing. Its limit is
\begin{equation}\label{eq:limit}
 M_\infty=\frac{h^4}{24}+\frac{dh^3}{3}+\frac{d^2h^2}{2},
\end{equation}
where $a$ is the limiting branch root in $(0.23,0.25)$ of
\[
 36a^4-18a^2+8a-1=0,
\]
$b=1-2a$, $d=\sqrt{(2a^2+b^2)/2}$, and $h=1-2d$. The certified enclosure is
\[
 0.00163824067397265<M_\infty<0.00163824067397268.
\]
\end{theorem}

The proof separates the individual fiber structure (Section~\ref{sec:fibers}), necessary stationary-point classification (Section~\ref{sec:classification}), the candidate family (Section~\ref{sec:family}), and the finite exact comparison (Section~\ref{sec:certificates}). The individual fiber boundary types are established in the theory of power-sum inequalities, joint R\'enyi ranges, and Vandermonde cells \cite{ursell,harremoes,vandermonde,positivegeo}; the orientation proof below is self-contained. We do not claim novelty for that boundary structure.

\section{Direct characterization of individual fibers}\label{sec:fibers}
Use sorted vectors. For equally long vectors $X,Y$ let
\[
 H_{X,Y}(t)=\#\{i:X_i\le t\}-\#\{i:Y_i\le t\}.
\]
We omit zero intervals in the sign word. Integration of the counting function gives
\begin{equation}\label{eq:count}
 p_k(X)-p_k(Y)=-k\int_0^\infty t^{k-1}H_{X,Y}(t)\,dt,\qquad k\ge1.
\end{equation}
The identity includes coordinates at zero. If a nonzero $H$ annihilates powers of degrees $0,\ldots,s-1$, its sign word has at least $s$ changes: otherwise a polynomial with a root in each sign-changing gap, of degree at most $s-1$, has product with $H$ of one strict sign on a set of positive measure. With exactly $s$ changes, the sign of $\int t^sH$ is the last nonzero sign of $H$, by taking the monic polynomial with these separating roots. Adjacent sign intervals can share an endpoint; use that endpoint as a root. A nonzero counting function has a nonzero interval of positive length.

\subsection{Signed-count endpoint lemma}
\begin{lemma}\label{lem:endpoints}
A vector of upper type $U=(0^{[m-j]},u,v^{[j-2]},w)$, $0\le u\le v\le w$, is the unique sorted maximizer of $p_4$ on its own $(p_1,p_2,p_3)$ fiber. The cases $j\le2$ mean at most two positive singleton coordinates. A vector of lower type $V=(c^{[p]},s,d^{[r]})$, $p+r=m-1$, $p,r\ge1$, $0\le c\le s\le d$, is the unique sorted minimizer on its fiber.
\end{lemma}
\begin{proof}
The sign word of $H_{U,Y}$ is a subsequence of $(+,-,+,-)$. Split at $v$. Before $v$ the only positive jump away from zero is the singleton $u$. Starting negative, a nonincreasing integer function with at most one remaining $+1$ jump cannot become strictly positive. After $v$ the only possible positive jump is the singleton $w$, so the same argument applies. Coincident $u,v$ or $v,w$ are merged into the jump at $v$, and $u=0$ into the initial value. Each side of $v$ has sign word a subsequence of $(+,-)$. With three lower moments equal, a nonidentical multiset $Y$ must have the full word $(+,-,+,-)$; hence $p_4(U)>p_4(Y)$ by \eqref{eq:count}. For $j\le2$, choose $v$ at either singleton or a coincident coordinate; the same bound applies.

For $V$, the sign word of $H_{V,Y}$ is a subsequence of $(-,+,-,+)$. Before $c$ it is nonpositive, between $c$ and $d$ the only positive jump is the singleton $s$, so it can only be positive then negative, and after $d$ it is nonnegative. Merging equal levels, or allowing $c=0$, does not affect the conclusion. With three fixed moments and distinct multisets the full word is required, giving $p_4(V)<p_4(Y)$. This also covers two-level vectors by choosing $s=c$ or $s=d$ for $m\ge3$.
\end{proof}
The same reasoning with two fixed moments shows that $C_{\max}=(c^{[m-1]},d)$, $c\le d$, uniquely maximizes $p_3$ at fixed $p_2$: its sign word is a subsequence of $(-,+,-)$, since the final singleton cannot cause a strict negative-to-positive transition. The vector $C_{\min}=(0^{[m-j]},u,d^{[j-1]})$, $u\le d$, uniquely minimizes $p_3$: its sign word is a subsequence of $(+,-,+)$. For $q\in[1/m,1]$, $C_{\max}$ exists by varying $d$ from $1/m$ to $1$. For $C_{\min}$ choose $j$ so that $1/j\le q\le1/(j-1)$ and vary $u$ from $1/j$ to zero, with $d=(1-u)/(j-1)$. At $q=1$ take a point mass, and at $q=1/m$ the uniform vector.

\subsection{Existence on every fiber: upper-type path}
Fix $q\in(1/m,1)$. For each support size $j\ge3$ with $q\ge1/j$, prescribe $u\in[0,1/j]$. The other $j-1$ coordinates have sum $1-u$ and comprise $j-2$ equal $v$ and one $w\ge v\ge u$. Solving their quadratic second-moment equation gives a unique ordered branch. At fixed $u$, the admissible range of $q$ has endpoints
\begin{align*}
 q_{\min}(u)&=u^2+\frac{(1-u)^2}{j-1},\\
 q_{\max}(u)&=(j-1)u^2+(1-(j-1)u)^2.
\end{align*}
Indeed $v$ ranges from $u$ to $(1-u)/(j-1)$, and the quadratic sum decreases as $v$ increases. Both endpoints decrease in $u$ on $[0,1/j]$ and $q_{\min}\le q_{\max}$. The allowed $u$ form a closed interval and the vectors vary continuously, including coalescent ends. At its upper endpoint $u=v$, giving the one-large-level vector on support $j$. At its lower endpoint either $u=0$ (if $q\ge1/(j-1)$), yielding the one-large-level vector on support $j-1$, or $v=w$, giving the $p_3$ minimum for $q$. The latter is terminal. When support $2$ is reached, its coordinates are determined by sum and $q$ and give the $p_3$ minimum. The arcs, descending from $j=m$, concatenate from $C_{\max}$ to $C_{\min}$. Reciprocal $q$ values permit collapsed endpoints with identical adjacent padded vectors. Their continuous $p_3$ image contains every value between the extrema. Every feasible $p_3$ therefore has an upper-type representative, uniquely maximizing $p_4$ by Lemma~\ref{lem:endpoints}.

\subsection{Existence on every fiber: lower-type path}
Let $r$ be the multiplicity of the largest level and $p=m-r-1$, $1\le r\le m-2$. At fixed $d\in[1/m,1/r]$ the remaining mass satisfies $s+pc=1-rd$, with $0\le c\le s\le d$. The admissible second moments have endpoints
\begin{align*}
 q_{\min}(d)&=rd^2+\frac{(1-rd)^2}{m-r},\\
 q_{\max}(d)&=\begin{cases}
 (r+1)d^2+\dfrac{(1-(r+1)d)^2}{m-r-1}, & d\le1/(r+1),\\
 rd^2+(1-rd)^2, & d\ge1/(r+1).
 \end{cases}
\end{align*}
The lower endpoint has $s=c$ and the upper $s=\min(d,1-rd)$ (either $s=d$ or $c=0$). Increasing $s$ increases the second moment on the ordered branch. These functions are continuous and increasing on their respective intervals from the uniform endpoint, with $q_{\min}\le q_{\max}$ and both reaching $1/r$ at $d=1/r$. For fixed $q\le1/r$, the allowed $d$ form an interval. The upper endpoint has $s=c$ and $r$ large copies. The lower endpoint has either $s=d$ and $r+1$ large copies (if $q\le1/(r+1)$), or $c=0$ and the $p_3$ minimum. The solution $c,s$ is continuous by the quadratic formula. Start at $r=1$ and upper endpoint $C_{\max}$. If $s=d$, continue with the next arc's upper endpoint, until $c=0$ or $r=m-2$ with $s=d$. In the latter case the $p_3$-minimizing support has $m-1$ large copies and one small. The arcs connect the two $p_3$ extrema, and every feasible third moment has a lower-type representative, uniquely minimizing $p_4$.

In sorted descending coordinates $X$ is a mixture of nested uniform vectors $U_j$, with coefficients $j(X_j-X_{j+1})$ and $X_{m+1}=0$. Upper types correspond to triangles with indices $(1,j-1,j)$ and lower types to $(r,r+1,m)$. These families are known from Harremo\"es \cite[Section~4]{harremoes}. The direct proof supplies the orientation for raw $p_4$ and uniqueness of the sorted endpoints including shared edges (triangle indices need not be unique on an edge).

\section{Necessary classification for the global maximum}\label{sec:classification}
The individual fiber theorem alone does not supply the unweighted cubic identities needed for the global comparison.

\subsection{Reduction to disjoint supports and rank}
Orient $W=(p_4(A)-p_4(B))/4>0$. If the lists share a coordinate $x$, deleting it and rescaling gives $W\le(1-x)^4M_{m-1}$; $x=1$ has width zero. If both lists are strictly positive, subtract the minimum across their union and renormalize by the new common sum. The sum is positive (otherwise both are uniform and $W=0$) and strictly less than one. Translation preserves the fourth-power difference by lower moment matching, and renormalization strictly increases $W$. Thus any disjoint maximizing pair has zeros in exactly one list.

On the fixed positive supports the constraints are the two sums and the equalities of $p_2,p_3$. Neither list has just one positive level: $p_3\ge p_2^2$, with equality exactly when all positive coordinates coincide, would force a common level. The four constraint gradients are independent. Otherwise a quadratic with common nonconstant coefficients and possibly distinct constants vanishes on the two sets of positive levels. Three distinct levels in either set force its nonconstant coefficients to vanish. In the remaining quadratic case both sets have two levels, and their sums coincide by Vieta. The common identity $p_3=(\text{sum of levels})p_2-(\text{product of levels})p_1$ forces their products to coincide, hence shared coordinates. Linear and constant dependencies also force all coefficients zero.

\subsection{Stationary levels and their order}
Lagrange multipliers give a cubic
\begin{equation}\label{eq:cubic}
 f(x)=4x^3-3\mu x^2-2\nu x
\end{equation}
taking value $\alpha$ on positive levels of $A$ and $\beta$ on those of $B$. Splitting repeated positive coordinates in opposite directions gives a tangent vector on the full-rank constraint manifold. Second variation implies $f'(a)\le0$ at repeated $A$ levels and $f'(b)\ge0$ at repeated $B$ levels. If $\alpha=\beta$, all positive levels lie among at most three roots; the first three power-sum equalities force signed multiplicities to vanish by the Vandermonde determinant (after multiplying each multiplicity by its positive level). Hence $\alpha\ne\beta$.

The signed positive-coordinate-weighted counting measure of $A-B$ annihilates powers $0,1,2$. It must have at least three sign changes, by a separating polynomial of degree at most two if fewer occur. Since the signs are distinguished by the cubic $f-(\alpha+\beta)/2$, at most three sign changes can occur. There are exactly three; the last sign is positive because integration of the monic cubic separating the groups equals the positive raw fourth-moment difference. Thus the occupied groups are $B,A,B,A$. The intermediate cubic has three simple roots, one in each separating gap, and positive leading coefficient, so $\alpha>\beta$.

Selecting one coordinate per group gives successive values $\beta,\alpha,\beta,\alpha$ of $f$. The mean value theorem gives positive, negative, and positive derivatives in that order. Hence $f'$ has two distinct real roots; the local maximum of $f$ is at least $\alpha$ and its local minimum at most $\beta$. Both horizontal levels have three real roots counted with multiplicity. Ordering roots on the monotone branches gives
\begin{equation}\label{eq:ordering}
 0<c<a_1\le a_2<s\le d<b,
\end{equation}
with $A$ roots $a_1,a_2,b$ and $B$ roots $c,s,d$. The occupied groups require $c$, at least one of $a_1,a_2$, at least one of $s,d$, and $b$. All six roots are positive, including unused roots. Possible coalescences are $a_1=a_2$ at the local maximum and $s=d$ at the local minimum. Assign their copies to $a_2$ or $d$ respectively. Second variation rules out repeated simple outer $A$ roots ($f'>0$) and repeated simple middle $B$ roots ($f'<0$). Indeed the tangent supported on two equal coordinates with entries $+1,-1$ satisfies all four linearized constraints and is tangent to a smooth curve by full rank. The Lagrangian second variation on it is $2f'$ on $A$ and $-2f'$ on $B$. In particular the last $A$ group $b$ is a singleton.

The zero group must be $A$: if $B$ had zeros, the unweighted signed counting measure would start negative and have only three changes, despite annihilating degrees $0$ through $3$, including count. This contradicts the separating-polynomial argument. Let $z$ be the zero count and $p$ the multiplicity of $c$. The cumulative count difference starts at $z$, after $c$ is $z-p$, after the $A$ low group is $m-1-p$, after the $B$ upper group is $-1$, and returns to zero at $b$. Each group has jumps of one sign. Three lower integrated moments vanish, so three strict changes require $z-p<0$ and $m-1-p>0$. Both middle groups have at least two coordinates. Therefore the necessary labels are
\begin{equation}\label{eq:labels}
\begin{gathered}
 A=(0^{[z]},a_1^{[\ell]},a_2^{[n]},b),\quad
 B=(c^{[p]},s^{[q_0]},d^{[r-q_0]}),\\
 1\le z<p\le m-2,\quad \ell,q_0\in\{0,1\},\\
 k=n+\ell=m-1-z,\quad r=m-p,\quad 2\le r\le k\le m-2.
\end{gathered}
\end{equation}
At coalescences take $\ell=0$ or $q_0=0$ as specified above. Here $q_0$ is a multiplicity label, not a power sum.

\subsection{Vieta identities and the four-entry base}
The unweighted triples $(a_1,a_2,b)$ and $(c,s,d)$, including unused roots, have equal first and second power sums by Vieta applied to \eqref{eq:cubic}. Subtract these equalities from the weighted moment equalities. If $q_0=1,r=2,\ell=1$, the resulting first two equations require $(k-2)a_2^j=(p-1)c^j$ for $j=1,2$, impossible since $p>1$ and $c<a_2$. If $q_0=1,r=2,\ell=0$, they require $(k-1)a_2^j=a_1^j+(p-1)c^j$; the ratio of the second right side to the first is strictly below $a_2$. Thus the largest level $d$ occurs at least twice. For $\ell=1$, the first-moment identity
\begin{equation}\label{eq:vieta}
 (n-1)a_2=(p-1)c+(q_0-1)s+(r-q_0-1)d
\end{equation}
excludes $n=1$ (then $r=2,q_0=0$) and $n=2,r\ge3$, using \eqref{eq:ordering}. In the surviving cases either $(n,\ell,r,q_0)=(2,0,2,0)$ (the proposed family), $(2,1,2,0)$ (the mixed case), or $n\ge3$.

For $m=4$, $k=r=2$ forces the family. With $b=1-2a$ and $c+d=1/2$, $p_2$ matching gives $cd=1/8-Q/4$, where $Q=p_2(A)$. The $p_3$ matching reduces to $-3(2a-1)^2(4a-1)/8=0$. The ordered positive solution is $a=1/4$, giving the claimed $M_4$ and unique pair. A shared-coordinate width is zero when $m=4$, so the base needs no certificate.

\section{Family existence, monotonicity, and asymptotics}\label{sec:family}
For $m\ge5$ the scalar equation \eqref{eq:scalar} has opposite signs at $1/3,1/2$. At $1/3$, $A$ is uniform on three positive coordinates while $B$ is nonuniform positive, hence $p_3(B)>1/9$. At $1/2$, $c=0,d=1/2,a=1/6,b=2/3$, giving $H_m=1/18>0$. For a unit-sum two-level curve, $dp_3/dp_2$ equals $(3/2)$ times the sum of levels. Consequently $H'_m\ge1/4$ because $a+b\ge2/3$ and $c+d\le1/2$. Thus the root exists uniquely. The signed counting measure of the matched pair annihilates degrees $0$ through $3$ and has at most five distinct levels. The positive mass at zero forces alternation of all five levels, so $0<c<a<d<b$ and $L_m=W>0$, where $L_m$ denotes the candidate width prior to proving optimality. This proof holds for real $m\ge5$ with multiplicities interpreted as positive real weights.

For strict monotonicity vary $n=m-2$ continuously. Choose $\mu,\nu$ so that $f(a)=f(b)=\alpha$ and $f(c)=f(d)=\beta$ for \eqref{eq:cubic}. The linear system is nonsingular since $a+b>c+d$. Integrating $xf(x)$ against the signed counting measure gives $\alpha-\beta=4(p_4(A)-p_4(B))>0$. Factor $f(x)-\beta=4(x-c)(x-d)(x-r_0)$. Evaluation at $a$ gives $r_0>a>c$, hence $f(x)<\beta$ on $[0,c)$. Differentiate the four matching constraints including the explicit $n$ weight at $c$:
\begin{equation}\label{eq:monotone}
 4L'_m=-c^4+\mu c^3+\nu c^2+\beta c
 =\int_0^c(\beta-f(x))\,dx>0.
\end{equation}
The weight at zero on $A$ contributes nothing to positive moments. Derivatives of the implicit $A$ and $B$ sums excluding weights are $0,-c$, and those of the matched second and third moment differences excluding weights are $c^2,c^3$. Substitution gives \eqref{eq:monotone}. No global optimality is assumed. The strict comparison $m=4$ to $m=5$ is certified below.

Uniformly for $q\in[1/3,1/2]$, $c=O(1/m)$ and $d\to\sqrt{q/2}$. The limiting $H$ retains the endpoint signs and slope lower bound under uniform convergence. Its unique zero is the limit of the roots $q_m$. Eliminating $d$ gives the quartic in Theorem~\ref{thm:main}, with its branch selected by the ordered scalar equation (on $a\in(1/6,1/3)$ the limiting $H$ is strictly monotone in $q$). The numerical bracket is only an enclosure. Since $(m-2)c\to h$, the generating polynomial of $B$ tends coefficientwise to $\exp(hz)(1+dz)^2$, yielding \eqref{eq:limit} for $L_\infty$. The checker encloses the limiting root and width.

\begin{theorem}[First-order convergence]\label{thm:asymptotic}
The sharp widths satisfy
\begin{equation}\label{eq:asymptotic}
 M_m=M_\infty-\frac{C}{m-2}+O((m-2)^{-2}),
 \qquad C=\frac{h^2d\,[a^2+ab+b^2-d(a+b)]}{2(a+b-d)}>0,
\end{equation}
where $a,b,d,h$ are evaluated at the limiting branch. A certified enclosure is
\[
 0.00117290490718552047<C<0.00117290490718552048.
\]
\end{theorem}
\begin{proof}
Write $t=1/(m-2)$, $h=1-2d$, $b=1-2a$. The matching equations are
\begin{align*}
 F_1(a,d,t)&=2a^2+b^2-2d^2-th^2=0,\\
 F_2(a,d,t)&=2a^3+b^3-2d^3-t^2h^3=0.
\end{align*}
At $t=0$, the Jacobian determinant with respect to $(a,d)$ is $24d(a-b)(a+b-d)\ne0$ since $0<a<d<b$ and $a+b>d$. The analytic implicit function theorem gives an analytic branch near zero, identified with the family by uniqueness and convergence. Its width is
\[
 W(t)=\frac{2a^4+b^4-2d^4-t^3h^4}{4}.
\]
At $t=0$, differentiation gives $4(a-b)a'-4dd'=h^2$ and $6(a-b)(a+b)a'-6d^2d'=0$. Eliminating derivatives yields $W'(0)=-C$ as in \eqref{eq:asymptotic}. The square bracket equals $a(a+b-d)+b(b-d)>0$. The independent checker verifies the determinant, derivative identity and directed enclosure of $C$. The equality $L_m=M_m$ is established in Section~\ref{sec:certificates}.
\end{proof}
\begin{remark}
The asymptotic statement is local and supplies no explicit finite-$m$ bound for the remainder term.
\end{remark}

\section{Global comparison by exact polynomial certificates}\label{sec:certificates}
\subsection{Necessary moment inequalities}
Let $Q_0=p_2(A)=p_2(B)$, $R_0=p_3(A)=p_3(B)$. Since $d$ is repeated in $B$, $Q_0\ge2d^2$ and $R_0\le dQ_0$, giving $2R_0^2\le Q_0^3$. For a stronger finite-$m$ bound let $t=R_0/Q_0\ge Q_0\ge1/m$, with $t\le d\le1/2$. Removing two copies of $d$ and using Cauchy--Schwarz gives
\begin{align*}
 Q_0&\ge2d^2+\frac{(1-2d)^2}{m-2}\ge2t^2+\frac{(1-2t)^2}{m-2},\\
 Q_0^3&\ge2R_0^2+\frac{(Q_0-2R_0)^2}{m-2},
\end{align*}
since the quadratic function increases on $[1/m,1/2]$. A second Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:variance}
 p_4(B)-\frac{R_0^2}{Q_0}
 =\sum_i B_i^2\left(B_i-\frac{R_0}{Q_0}\right)^2
 \ge\frac{(Q_0-R_0/Q_0)^2}{m}.
\end{equation}
Also
\begin{align*}
 4W&\le p_4(A)-\frac{R_0^2}{Q_0}
 \le\sum_i A_i^2(A_i-b)^2\\
 &\le b^2a_2(1-b)\le\frac{b^2(1-b)^2}{n}\le\frac1{16n}.
\end{align*}
The middle inequality follows because $R_0/Q_0$ minimizes the quadratic sum in the center; the next uses $A_i\le a_2$ for all entries other than $b$. Thus for $m\ge8$ a maximizing nonshared pair requires $n\le10$, since the certificate gives $L_8>1/(64\cdot11)$ and the family is increasing.

\subsection{Two-variable comparison polynomials}
Put $x=a_2/b$, $y=xv=a_1/b$ with $0\le x,v\le1$, and
\begin{equation}\label{eq:relative}
 S=1+nx+\ell y,\quad Q=1+nx^2+\ell y^2,\quad
 T=1+nx^3+\ell y^3,\quad P=1+nx^4+\ell y^4.
\end{equation}
Here $S$ is a relative normalization denominator, not the original total mass. Then $Q_0=Q/S^2$, $R_0=T/S^3$. The necessary inequalities and sufficient comparison polynomials for a rational target $U$ are
\begin{align}
 G&=Q^3-2T^2\ge0,\label{eq:G}\\
 G_m&=(m-2)G-(SQ-2T)^2\ge0,\label{eq:Gm}\\
 H&=4US^4Q-PQ+T^2,\label{eq:H}\\
 H_m&=4US^4Q^2-PQ^2+T^2Q+\frac{(Q^2-ST)^2}{m}.\label{eq:Hm}
\end{align}
Nonnegativity of $H$ (respectively $H_m$) implies $W\le U$ by the preceding bounds. In the surviving mixed case $n=2,\ell=1,r=2,q_0=0$, impose additionally
\begin{equation}\label{eq:K}
 K=(Q+Z^2-1-x^2)^2-2QZ^2\ge0,\qquad Z=1+x+y.
\end{equation}
To derive this, let $u=c/b$, $j=s/b$, $h=d/b$, $V=\sqrt{Q/2}$. The unweighted equalities give $j+h=Z-u$ and $j^2+h^2=1+x^2+y^2-u^2$, with $0\le u\le y$ and $j\le h\le V$. Since $Z-u\ge1+x\ge V$ (indeed $2(1+x)^2-Q=1+4x-y^2>0$), the function $h^2+(Z-u-h)^2$ increases for $h\ge(Z-u)/2$ and is at most $V^2+(Z-V)^2$. Its left side is at least $1+x^2$, so $2ZV\le Q+Z^2-1-x^2$. Squaring gives \eqref{eq:K}.

\subsection{Finite certificate protocol and coverage}
The supplied standalone checker reconstructs these polynomials and validates exact dyadic box covers. Each box has all Bernstein coefficients of an infeasibility polynomial ($G$, $G_m$, or $K$) strictly negative, or all coefficients of a comparison polynomial $H$, $H_m$, $H-\lambda G$ or $H_m-\lambda G$ nonnegative. The checker binds the allowed comparison and infeasibility polynomials to each specific cover; the small-count covers use $G_m$ and $H_m$ without a multiplier. Multipliers are nonnegative rationals: on the necessary region $G\ge0$, a nonnegative certificate for $H-\lambda G$ or $H_m-\lambda G$ implies the required comparison. Since the Bernstein basis is nonnegative and sums to one on the unit box, every accepted box proves the comparison or infeasibility. Exact dyadic volume and pairwise interior nonoverlap ensure the finite closed boxes cover the entire unit square: any missing relative-open neighborhood would have positive area. Univariate cases use the full interval in the unused coordinate. Numerical optimization is not an acceptance test.

The 196 certificates split into three groups, summarized in Table~\ref{tab:covers}.
\begin{table}[htbp]
\centering\small
\caption{Exact certificate groups for the global comparison.}\label{tab:covers}
\begin{tabular}{@{}lrrl@{}}\toprule
Group & Covers & Leaves & Range\\\midrule
Small counts & 20 & 987 & $m=5,\ldots,8$\\
Uniform comparisons & 20 & 482 & $m\ge8$\\
Finite-count comparisons & 156 & 1212 & $m=9,\ldots,60$\\\midrule
Total & 196 & 2681 & \\\bottomrule
\end{tabular}
\end{table}
\begin{itemize}
\item Small-count covers: for $m=5,\ldots,8$ use $G_m$ and $H_m$ (also $K$ for the mixed case). Targets $0.001216,0.001325,0.001390,0.001435$ lie strictly below the family widths; all nonfamily labels are covered. CAS root isolation is not required.
\item Uniform covers: for $1\le n\le10$, $\ell=0,1$, $n+\ell\ge2$, use 19 covers with targets $0.001638240675$ for $n\le2$, $0.00161825$ for $n=3$, $0.001437$ for $n=4$, and $0.0013$ for $n\ge5$. A twentieth cover using $K$ gives $0.00161825$ for the mixed case. Since $L_9>0.001437$, only $n\le3$ survive when $m\ge9$. Since $L_{61}>0.00161825$, only the family survives when $m\ge61$.
\item Finite-count covers: three per $m=9,\ldots,60$, for $n=3,\ell=0,1$ and $n=2,\ell=1$ with $K$. Use $G$ and $H_m$ with rational targets strictly below $L_m$ verified by directed radical brackets. All remaining nonfamily labels are excluded.
\end{itemize}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Induct from the four-entry base. If a coordinate is shared, then $W\le M_{m-1}=L_{m-1}<L_m$. Every nonshared competitor is excluded by the relevant certificates or analytic necessary conditions. The surviving family is unique by Section~\ref{sec:family}. Hence $M_m=L_m$ for all $m\ge4$, and the limit follows from the family limit.
\end{proof}
The supplied package checks 196 covers and 2681 leaves, root brackets for $m=5,\ldots,61$ and infinity, target binding, case coverage, and the exact $m=4$ witness. The second implementation uses direct integer affine power-to-Bernstein conversion rather than de Casteljau subdivision. Both use the same certificate data and analytic reduction; this is not external peer review or a formal proof assistant certification.

\section{Regular fibers and a prediction corollary}\label{sec:prediction}
\begin{proposition}\label{prop:regular}
For fixed $m\ge4$, every strict normalized gap $0\le g<M_m$ of the fourth elementary coefficient is attained by positive lists with pairwise distinct entries within each list.
\end{proposition}
\begin{proof}
At the family extremizer the Jacobian of the two sums and the second/third moment differences with respect to the four level means has determinant
\[
 -24(a-b)(c-d)(m-2)(a+b-c-d)\ne0
\]
by strict order. The real implicit function theorem permits distinct small positive former zeros and distinct zero-sum perturbations of the repeated blocks, solving the four equalities by small changes in level means. Positive simple lists thus approach the sharp width. For $0<g<M_m$, choose an approximant of width $w>g$ and apply the common affine map $X_i\mapsto sX_i+(1-s)/m$ to both lists with $s=(g/w)^{1/4}$. Lower matching and positivity persist and the quartic difference scales by $s^4$. Gap zero uses identical positive simple lists.
\end{proof}
\begin{corollary}[Exact-information minimax error]\label{cor:minimax}
Given exact $p_1=S,p_2,p_3$ of an otherwise unknown nonnegative length-$m$ list, the worst-case deterministic absolute-error minimax error over all such observations equals
\[
 \frac12 M_m S^4\quad\text{for }e_4,\qquad
 2M_mS^4\quad\text{for }p_4.
\]
\end{corollary}
\begin{proof}
On any fixed nonempty fiber the midpoint of its minimum and maximum is optimal for absolute loss, with error half their difference. The two endpoints give the lower bound for every estimator. Taking the maximum over fibers and using Newton's identities and homogeneity proves the assertion. Intermediate values need not be feasible.
\end{proof}
The corollary is an elementary decision-theoretic consequence rather than a new minimax principle. Physical critical-layer assumptions are outside this manuscript.

\section{Prior work and reproducibility}\label{sec:prior}
Harremo\"es \cite[Section~4]{harremoes} parametrizes the boundary of the joint R\'enyi range. For orders $2,3,4$, $H_k=(1-k)^{-1}\log p_k$ is an invertible decreasing coordinate transformation, so a raw $p_4$ maximizer at fixed $p_2,p_3$ is an $H_4$ minimizer. The direction of the extremum is proved independently in Section~\ref{sec:fibers}; this avoids relying on conventions for entropy order and boundary orientation. For example the exact $m=4$ pair has $p_2=3/8$, $p_3=5/32$, $p_4(A)=18/256$ and $p_4(B)=17/256$. The established boundary families are not claimed as new. The candidate contribution concerns global raw fourth-moment width, sharp equality classification, the algebraic limit and first-order convergence. Priority has not been established.

\paragraph{Vandermonde-cell interpretation.}
Let $\Pi_{m,4}=\{(p_2(X),p_3(X),p_4(X)): X\ge0,\ p_1(X)=1\}$, in the convention of \cite{vandermonde}. If $D_m$ is its projection onto the first two coordinates, then Theorem~\ref{thm:main} evaluates the maximum vertical width
\[
 \max_{(q,r)\in D_m}\left(\max\{w:(q,r,w)\in\Pi_{m,4}\}
 -\min\{w:(q,r,w)\in\Pi_{m,4}\}\right)=4M_m.
\]
This is a direct reformulation of the finite-dimensional theorem, not a new boundary parametrization. The limit of these finite-dimensional widths is $4M_\infty$; we do not identify it here with the maximum vertical width of the closure of the increasing union of the cells without a separate argument.

Ursell's classical work on sums of powers \cite{ursell} is an antecedent of the modern Vandermonde-cell theory. Reznick \cite[p.~444]{reznick} attributes the nonnegative power-sum map boundary characterization to Ursell; Reznick's paper studies inequalities for products of power sums. Our consultation of that paper does not constitute an exhaustive comparison of all its results, and Ursell's original full text has not yet been obtained. Acevedo, Blekherman, Debus and Riener \cite[Theorem~2.4, Corollary~2.10, Proposition~2.15]{vandermonde} give boundary multiplicity types, uniqueness of boundary preimages up to permutation, the orientation of smooth extrema and interval fibers of the projection. Their Theorem~4.4 describes boundary patches of the limiting cell. Mohammadi and Seemann \cite[Theorem~2.1 and Lemma~2.2]{positivegeo} further study parametrizations and algebraic boundary equations, including dimension four. These results closely overlap the endpoint geometry in Section~\ref{sec:fibers}. Recovery from power sums is studied in \cite{recovery}. Our specific optimization is the global maximum of the raw vertical width, including the choice of extremizing multiplicities and the finite-count rate. We have not identified that same optimization formula in the consulted portions of these works; this is not a priority determination.

The degree principle for symmetric functions and geometry of hyperbolic polynomial slices give important antecedents \cite{timofte,riener,kostov,rs}. The present analytic classification uses necessary stationary levels and the finite certificate comparison, not a claim that few-distinct-level methods are new. A complete priority investigation, including equivalent width optimizations in the citation chain, remains necessary.

\subsection*{Executable supplement}
The frozen S43 verification supplement contains \texttt{verify.py} (integer de Casteljau subdivision), \texttt{audit43.py} (direct affine Bernstein transform), three JSON cover files, directed root-bracket outputs, saved certificates and a SHA-256 manifest. It is packaged with this manuscript. Python 3.10 or newer and SymPy 1.14.0 are sufficient. Run the following commands from the supplement directory:
\begin{verbatim}
sha256sum -c SHA256SUMS
python verify.py
python audit43.py
sha256sum -c SHA256SUMS
\end{verbatim}
The expected finite-check counts are 223044 and 139177. These are workload/acceptance-check counts, not a count of analytic theorems. Both checkers use exact arithmetic and the same proof data; human examination of the analytic reduction is still required. The S45 review package retains the frozen S43 mathematical verification data and records an additional source comparison and executable replay; it does not confer external validation.\subsection*{Declarations}
\textbf{AI use and human review.} Generative AI (ChatGPT) was used extensively in mathematical exploration and derivation, generation and checking of computational certificates, and manuscript drafting and editing. The manuscript text is primarily AI-generated. The human author reports understanding the main theorem only and judges the work reasonably correct; full independent human review of the proofs and computational evidence has not been completed. No AI system is named as an author. 

\textbf{Funding and competing interests.} The author confirms no funding and no competing interests for this work.

\textbf{Human contributions.} The author directed the research, selected continuing research questions, reviewed the main theorem, and approved preparation of the manuscript. \par\textbf{Correspondence and acknowledgments.} Email omitted at the author's request. No acknowledgments.

\textbf{Licensing.} License designations: CC BY 4.0 for the article and original verification data; MIT for the original verification code. These apply only to rights held by the author, not third-party material or dependencies (see the accompanying scope notice).

\end{document}